%% file: residues.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs,pict2e}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Products of two primes in every reduced class for almost all moduli},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\cD}{\mathcal D}
\newcommand{\cB}{\mathcal B}

\newcommand{\cM}{\mathcal M}
\newcommand{\cT}{\mathcal T}
\newcommand{\cG}{\mathcal G}
\newcommand{\ov}{\overline}
\newcommand{\bh}{\mathbf h}
\newcommand{\bt}{\mathbf t}

\newcommand{\st}{\sideset{}{^*}\sum}
\DeclareMathOperator{\tr}{tr}

\makeatletter
\renewcommand*\l@section{\vskip3.1pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Products of two primes in every reduced class\\[3pt]
for almost all moduli\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
For all but $O_A(Q\log\log Q/\log Q)$ integers $Q<l\le2Q$ we obtain
\[
  \#\{p,r\le l:p,r\text{ prime},\ pr\equiv a\bmod l\}
     =\frac{\pi(l)^2}{\varphi(l)}
                  \big(1+O_A((\log l)^{-A})\big)
\]
simultaneously for all reduced classes $a\bmod l$, with $A>0$ fixed.
The same exceptional set bound holds if both primes are restricted
to $[1,l/(\log l)^K]$ for fixed $K>0$, with the corresponding main term.
For more than $37\%$ of the moduli, every reduced class contains
a product of two distinct primes at most $l^{1-1/1000}$.
The exceptional set can contain every prime modulus. The result
concerns the version of Erd\H{o}s's question in which the modulus ranges
over all positive integers.

For primes up to $X$, the sum over all moduli up to
$X\exp(o(\sqrt{\log X}))$ of the maximum absolute error over reduced
classes is $o(X^2/\log^2 X)$. We allow both intervals of summation to
depend on the class, together with a cutoff on the product.
The orders of the bounds for the exceptions with fixed $K$
and for the sum of the errors also follow from an earlier estimate
of the author with the sieve arguments given here.
We extend the range for shortening the variables by proving
a bilinear bound for
moduli $qt$ with $t$ a varying prime and $q$ fixed, with no upper
bound on $q$ in terms of $t$. Its proof uses an eighth power of a
matrix and a sixth moment of short sums of reciprocals in intervals
whose origins may depend on the multiplier.
\end{abstract}
\tableofcontents
\clearpage
\input{problem}
\input{prime}
\input{majorant}
\input{reciprocals}
\input{matrix}
\input{fourier}
\input{counts}
\input{finish}
\input{references}

\end{document}

%% file: problem.tex
\section{How many moduli have a missing class?}\label{sec:problem}

There are $22$ primes below $91$ coprime to $91$ and $72$ reduced
residue classes. The $22^2$ ordered products occupy all but one
of the classes. The class of $1$ contains the products
$3\cdot61$, $5\cdot73$, $31\cdot47$, $53\cdot79$ and their
reversals. The class of $8$ is empty. One way to check the latter
claim is to take the least positive representative of $8/p$ modulo
$91$ for each of the $22$ primes $p$. None is prime.
We ask how often, as the modulus varies, even one class can be empty.

Erd\H{o}s, Odlyzko and S\'ark\"ozy \cite[pp.~229--230]{EOS}
fix a \emph{prime} modulus $q$ and record Erd\H{o}s's conjecture
that for every sufficiently large such $q$, every reduced class
contains a product of two primes at most $q$. The version for all
sufficiently large integers is also called the
Erd\H{o}s--Odlyzko--S\'ark\"ozy conjecture
\cite{Banks,BS}. We work with counting measure on the integers.
The moduli for which we prove a uniform asymptotic formula have a
specified factorisation, which excludes all prime moduli.

For an interval $I$ write $P_l(I)$ for the number of primes in $I$
coprime to $l$. For a reduced class $a\bmod l$ put
\[
    \Delta_l(n,a)=\ind_{n\equiv a\bmod l}
                  -\frac{\ind_{(n,l)=1}}{\varphi(l)}.
\]
Write $p,r$ for primes and count pairs in order.
Define
\begin{equation}\label{eq:error}
 E_l(M,N)=\max_{(a,l)=1}\ \sup_{I,J,y}
         \abs{\sum_{\substack{p\in I,\ r\in J\\pr\le y}}\Delta_l(pr,a)},
\end{equation}
where $I\subset[0,4M],J\subset[0,4N]$ are intervals with any
convention at the endpoints and $y$ is real. Without the cutoff
on the product, the subtracted average is $P_l(I)P_l(J)/\varphi(l)$.
Write $E_l(X)=E_l(X,X)$. Take $E_1(X)=0$. We write $l\sim Q$ for $Q<l\le2Q$.

\begin{thm}\label{th:classes}
Let $L=\log Q$, $1\le V\le Q^{1/10}$ and $X=Q/V$.
For any fixed $A>0$ the inequality
\[
                       E_l(X)\le \frac{X^2}{Q L^A}
\]
holds for all but
\begin{equation}\label{eq:exceptions}
               O_A\left(Q\,\frac{\log V+\log L}{L}\right)
\end{equation}
integers $l\sim Q$. For all sufficiently large $Q$, the inequality
holds for more than $99\%$ of the integers $l\sim Q$ when $V=Q^{1/70000}$,
and for more than $37\%$ when $V=Q^{1/1000}$.
\end{thm}

Take $V=1$ and both intervals equal to $[1,l]$. Since
$P_l([1,l])=\pi(l)+O(\log l)$, increasing $A$ by two gives the
formula in the abstract. For $V=L^K$ one may take both intervals
equal to $[1,l/(\log l)^K]$. They lie in $[0,2X]$ and have length
$\gg_K X$. In both applications one may also prescribe any fixed
positive proportion of either interval at the upper end.
One can require distinct primes. Indeed, the congruence
$p^2\equiv a\bmod l$ has at most $2^{\omega(l)+1}$ roots modulo $l$
by the Chinese remainder theorem, where $\omega(l)$ counts the
distinct prime divisors. Each root occurs at most twice up to $2X$ in these applications.
For either fixed power $V=Q^\delta$ in the last assertion
take both intervals to be $[X/2,X]$. Every reduced class of each
of the indicated moduli contains a product of distinct primes at
most $l^{1-\delta}$.

We can also sum the errors over every modulus, including those
omitted in Theorem~\ref{th:classes}. We use $\log^+ u=\max(0,\log u)$.

\begin{thm}\label{th:all}
Suppose $X=\sqrt{MN}$, $X^{9/10}\le M\le N$. Put $L=\log X$,
$\ell=\log L$ and $H_0=\log(X/M)$. For $0\le B\le L/10$ one has
\begin{equation}\label{eq:all}
             \sum_{l\le X\exp(B)} E_l(M,N)
                 \ll \frac{X^2}{L^3}(B+\ell)(B+\ell+H_0).
\end{equation}
For fixed $D>0$ and $X/L^D\le Q\le X^{11/10}$ one has
\begin{equation}\label{eq:one}
             \sum_{l\sim Q} E_l(M,N)
                    \ll_D \frac{X^2}{L^3}(\ell+\log^+(Q/M)).
\end{equation}
\end{thm}

For $M=N=X$ the bound in \eqref{eq:all} is $o(\pi(X)^2)$
if $B=o(\sqrt L)$. With weights $\log p\log r$ on both the
count and its average the right side in this case is
$O(X^2(B+\ell)^2/L)$ by partial summation.
The saving for all moduli in \eqref{eq:all} is limited.
Arbitrary powers of the logarithm will be saved on a subfamily.
All constants involving the Siegel--Walfisz theorem may be ineffective.

\subsect{An application to integers with two prime factors}
One can let the ratio of the two prime factors grow faster
than every fixed power of the logarithm. Put
\[
 \mathcal S(X,W)=\{n\in(X^2,2X^2]: n=pr,\quad Xe^{-W}<p\le X\}.
\]
Each integer is counted once since $r>X$. Here is an estimate
for the discrepancy of this set with a moving endpoint.

\begin{cor}\label{cor:strip}
Let $1\le W\le L/10$, $0\le B\le L/10$.
Then $\#\mathcal S(X,W)\asymp X^2W/L^2$, and
\begin{equation}\label{eq:strip}
 \sum_{l\le Xe^B}\max_{(a,l)=1}\sup_y
  \abs{\sum_{\substack{n\in\mathcal S(X,W)\\n\le y}}\Delta_l(n,a)}
 \ll \#\mathcal S(X,W)\,\frac{(B+\ell)(B+W+\ell)}{L}.
\end{equation}
\end{cor}
\begin{proof}
For fixed $p$ there are $\asymp X^2/(p L)$ primes $r$ in
$(X^2/p,2X^2/p]$. Also
$\sum_{Xe^{-W}<p\le X}1/p\asymp W/L$ by summing on intervals
of bounded ratio using the prime number theorem.
Split the range of $p$ into $O(W)$ intervals $M/2<p\le M$
with the last one truncated, and set $N=X^2/M$.
Then $M\ge Xe^{-W}$ and $r\le4N$. Use the difference of the
cutoffs at $\min(y,2X^2)$ and $X^2$ for $y>X^2$ and apply
\eqref{eq:all} with $H_0\le W$.
\end{proof}

For example, $B=L^{1/4}$ and $W=L^{2/3}$ give a bound
$O(L^{-1/12})$ times the size of the set. This example concerns a
band of products around the square root of the integer. It gives
no estimate of this strength for all semiprimes or for primes.

\subsect{Comparison with earlier work}
Character orthogonality turns the error for one class, when $I=J$,
into a sum of squares of character sums with phases.
For $I=[1,l]$, taking absolute values of the summands gives exactly
\[
    \frac1{\varphi(l)}\sum_{\chi\ne\chi_0\bmod l}
          \abs{\sum_{p\le l}\chi(p)}^2
       = P_l(I)-\frac{P_l(I)^2}{\varphi(l)} .
\]
This exceeds the main term by an unbounded factor, as discussed
for example in \cite[\S1]{Banks}. Friedlander, Kurlberg and
Shparlinski \cite[Theorem 1]{FKS} obtain mean square estimates over
the classes and the moduli together, including one over prime
moduli. A single missing class for each modulus at $X=Q$ is
consistent with their bounds.

For each sufficiently large integer modulus $l$,
Matom\"aki and Ter\"av\"ainen \cite[Theorems 1.1 and 1.3]{MT}
cover at least $(2/3-\eps)\varphi(l)$ classes by products of two
primes up to $l$. If $l$ is cube-free they cover at least
$(11/16-\eps)\varphi(l)$ classes by two and every reduced class
by three. Shparlinski \cite{Shp} studies products with an almost
prime factor. Banks and Shparlinski \cite[Theorem 1.2]{BS} bound
the number of missing classes for powers of a fixed prime.
Banks \cite{Banks} studies two factors in Granville's random model.
Rakhmonov \cite[Theorem 1]{Rakh} considers two primes of different
lengths and moduli with factorised weights, with the class given by
a common even integer.

The starting point for our proof is a centred bilinear estimate
of the author \cite[Theorem 1.3]{Bal} and its variant
\cite[Proposition 2.2]{Div}. In Section~\ref{sec:majorant} we show
that \cite[Theorem 1.3]{Bal} already suffices, with the sieve
arguments given here, for the order of the exceptional set in
\eqref{eq:exceptions} and the bounds of Theorem~\ref{th:all}.
The new estimate, proved independently below, gives a wider
range for shortening both prime variables. The improvement
matters in the fixed-power examples of Theorem~\ref{th:classes}.
Both earlier estimates allow a squarefree varying factor of the
modulus. Here the varying factor is prime.

\subsect{Where the gain comes from}
Write $l=qt$ with $t$ prime and $(q,t)=1$. On the progression
$pr\equiv a\bmod q$ we ask whether the products coprime to $t$
are equidistributed modulo $t$. Subtracting their average leaves
a kernel whose row sums vanish. The discrepancy for the average
itself has the smaller modulus $q$, where the multiplicative large
sieve suffices. Section~\ref{sec:prime} implements this separation.
Section~\ref{sec:majorant} treats the cost of omitting moduli.

For the centred kernel, a change of indices from \cite{Bal} puts
two copies of the sum into a matrix. In its eighth power, a
single Fourier transformation leaves eight sums of reciprocals
on short translated intervals. The origin of each interval
depends on the class. Section~\ref{sec:recip} gives a sixth
moment with a maximum over the origins. The two remaining
powers are used in a mean square over the common residue. This
is the step which replaces the complete correlation estimates
for Kloosterman sums in the earlier proof.
Sections~\ref{sec:matrix}--\ref{sec:finish} give the argument.

We write $e(z)=\exp(2\pi i z)$, $e_d(z)=e(z/d)$.
A quotient modulo an integer uses the modular inverse, and a
star on a residue sum restricts it to the units. We use $R^{o(1)}$
in upper bounds for a factor $O_\eta(R^\eta)$ for every $\eta>0$.
In the local estimates this convention is uniform in $q$.

%% file: prime.tex
\section{Separating one prime factor of the modulus}\label{sec:prime}

For $t$ prime and $a_t$ a unit modulo $t$, set
\begin{equation}\label{eq:kernel}
    C_{t,a_t}(m,n)=\ind_{mn\equiv a_t\bmod t}
                         -\frac{\ind_{t\nmid mn}}{t-1}.
\end{equation}
For $l=qt$ with $(q,t)=1$, specifying $a\bmod l$ is the same as
specifying $a_t\bmod t$ and $b_t\bmod q$. On the progression
$mn\equiv b_t\bmod q$, the first term of \eqref{eq:kernel} tests
the desired class, and the second averages over the $t-1$ reduced
lifts of $b_t$. Both choices may depend on $t$.

\begin{thm}\label{th:local}
Let $R\ge2$ and let $q\ge R^{18}$ be an integer. Let
$1\le V\le R^{1/33}$ and $S=R/V$. Take two complex sequences
$\alpha,\beta$, each bounded in modulus by one and each supported
on an interval of length at most $4qS$ anywhere on the real line.
For each prime $t\sim R$ coprime to $q$ choose units
$a_t\bmod t$ and $b_t\bmod q$. Then
\begin{equation}\label{eq:local}
  \sum_t\abs{\sum_{mn\equiv b_t\bmod q}
                  \alpha_n\beta_m C_{t,a_t}(m,n)}
       \ll_\eta q S^2 (V^{33}/R)^{1/48} R^\eta
\end{equation}
for any $\eta>0$. The sequences may depend on $q$.
\end{thm}

For a given $t$, the expected scale for the uncentred count is
$(qS)^2/(qt)\asymp qS^2/R$. The estimate saves a power of $R$
on the sum of these scales when $V\le R^{1/33-\delta}$ for fixed
$\delta>0$. We first deduce the assertions about primes.

For comparison, \cite[Theorem 1.3]{Bal} gives a saving $R^{0.009}$
for lengths comparable to $qR$ and $q\ge R^{54}$, with no upper
bound on $q$. Theorem~\ref{th:local} gives $R^{1/48-\eta}$ in
that case, works for $q\ge R^{18}$, and allows arbitrary
translations of both supports. The row $s=8$ of
\cite[Proposition 2.2]{Div} allows $q$ down to $R^{16.54}$
with different restrictions on the lengths and the upper bound
$q\le R^C$ for fixed $C$.

\begin{prop}\label{prop:good}
Suppose $X=\sqrt{MN}$, $X^{9/10}\le M\le N$.
Let $D>0$ be fixed, $X/(\log X)^D\le Q\le X^{11/10}$ and set
$L=\log X$, $V=\max(1,Q/M)$. Given $A,\eps>0$, one can choose
$C=C(A,\eps,D)>0$ with the following property. Put
\begin{equation}\label{eq:UP}
       U=V^{33+\eps} L^C,\qquad P=\tfrac12 Q^{1/19}.
\end{equation}
Let $\cG$ consist of the integers $l\sim Q$ having a prime
divisor $t\in(U,P]$ of multiplicity one. Then
\begin{equation}\label{eq:good}
                   \sum_{l\in\cG} E_l(M,N)\ll_{A,\eps,D} X^2 L^{-A}.
\end{equation}
\end{prop}

\subsect{The part with the smaller modulus}
For a character $\chi$ let $\chi^*$ denote its primitive inducing
character and $\chi_0$ the principal character of the given modulus.
The following standard estimate will also handle the small moduli
in Theorem~\ref{th:all}.

\begin{lem}\label{lem:sieve}
Let $X,M,N,L$ be as in Proposition~\ref{prop:good}. Given
$A>0$, let $Z\le X L^{-C_1}$ with $C_1$ sufficiently large
in terms of $A$. Write
$S_I(\chi)=|\sum_{p\in I}\chi^*(p)|+L$.
Uniformly for intervals $I\subset[0,4M]$ and $J\subset[0,4N]$,
\begin{equation}\label{eq:ls}
 \sum_{q\le Z}\frac1{\varphi(q)}
   \sum_{\substack{\chi\bmod q\\ \chi\ne\chi_0}}
                       S_I(\chi) S_J(\chi) \ll_A X^2 L^{-A}.
\end{equation}
\end{lem}
\begin{proof}
A primitive character of conductor $f>1$ occurs with total weight
$\sum_{q\le Z,\,f\mid q}1/\varphi(q)\ll L^2/f$.
For $f\le L^{D_1}$ the Siegel--Walfisz theorem gives
$S_I(\chi)\ll_{B,D_1}M L^{-B}$ for any fixed $B$,
by partial summation and differencing, treating endpoints below
$\sqrt M$ trivially. Use the same estimate with $N$ for $J$.
This saves an arbitrary power for fixed $D_1$.
For $f\sim F$ above this cutoff use Cauchy--Schwarz on the
primitive characters and the multiplicative large sieve.
The total contribution is
\begin{align*}
 &\ll \frac{L^2}F\sqrt{M(M+F^2)N(N+F^2)}\\
 &\ll L^2 X\big(X/F+\sqrt M+\sqrt N+F\big).
\end{align*}
The extra $O(F^2L^2)$ in each mean square is absorbed since
$M\ge X^{9/10}$. For the two classical inputs see
\cite[Corollary 5.29 and Chapter 7]{IK}.
Sum on dyadic blocks and choose $D_1$ and $C_1$ large enough.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:good}]
Suppose $U<P$. First fix $I,J$, omit the product cutoff and allow the class to vary.
By positivity of the absolute errors we can count a modulus
once for every suitable choice of $t$. Separate the primes into
dyadic blocks $R<t\le2R$, beginning at $R=U$ and truncating at $P$.
Write $l=qt$. Then $Q/(2R)<q\le2Q/R$, so $q\ge R^{18}$.
At each $l$ the signed error in \eqref{eq:error} splits exactly as
\begin{align}
 &\sum_{\substack{p\in I,\ r\in J\\pr\equiv a\bmod q}}
                       C_{t,a}(p,r) \label{eq:piece1}\\
 &\quad+\frac1{t-1}\left(
   \sum_{\substack{p\in I,\ r\in J\\t\nmid pr}}
                 \ind_{pr\equiv a\bmod q}
                -\frac{P_l(I)P_l(J)}{\varphi(q)}
                    \right).                                   \label{eq:piece2}
\end{align}

For fixed $q$ apply Theorem~\ref{th:local} to \eqref{eq:piece1}
with the two prime indicators. The unused labels in the block
may be assigned arbitrary classes when enlarging the sum of
absolute values. We have $4qS\ge2Q/V$ and
$Q/V\le M\le N$. Thus we can divide the rectangle into
$O(MN V^2/Q^2)$ pieces satisfying the support conditions.
This partition is the same for all the labels at the given $q,R$.
After summing over $q$ we get the bound
\begin{equation}\label{eq:recover}
  \ll_\eta \frac{MN V^2}{Q^2}\frac{Q^2}{V^2}
                   (V^{33}/R)^{1/48}R^\eta
     = O_\eta\big(X^2 (V^{33}/R)^{1/48}R^\eta\big).
\end{equation}
Choose $\eta$ so small that
$(33+\eps)(1/48-\eta)>33/48$. The sum over $R\ge U$ saves
any prescribed power of $L$ when $C$ is large.

For \eqref{eq:piece2} use character orthogonality modulo $q$.
The principal character cancels the displayed main term. For each
other character,
\[
   \sum_{p\in I,\ p\ne t}\chi(p)=\sum_{p\in I}\chi^*(p)+O(L)
\]
since only primes dividing $qt$ need correction. The same holds
for $J$. Since $\sum_{t\sim R}1/(t-1)\ll1$ and the majorants
$S_I,S_J$ do not depend on $t$, the bound for this block is
a constant times the left side of \eqref{eq:ls}, with
$Z=2Q/R\le 2M L^{-C}$. Lemma~\ref{lem:sieve} allows the sum
over $O(L)$ blocks.

Finally divide $[0,4M]\times[0,4N]$ into $K^2$ grid cells of
equal dimensions, taking $K=\lceil L^{A+5}\rceil$ and assigning
endpoints consistently. For any rectangle $I\times J$ cut off by
$pr\le y$, at most $O(K)$ cells meet the boundary, by monotonicity
of the hyperbola. Use inner and outer approximations by unions
of cells. Since the counts are nonnegative, the only cost beyond
the sum of the absolute errors for all grid cells is the change
in the main term on the boundary. It is
$O(K(M/K+1)(N/K+1)/\varphi(l))$ per modulus, uniformly in $y$.
Its sum is acceptable since
$\sum_{l\sim Q}1/\varphi(l)\ll1$. Choose the precision in the
fixed-rectangle argument to pay for all $K^2$ cells.
This proves \eqref{eq:good}.
\end{proof}

With no $t$ to remove, the proof for \eqref{eq:piece2} and the same
grid give, for each fixed $A>0$ and sufficiently large $D=D(A)$,
\begin{equation}\label{eq:small}
                 \sum_{l\le X/L^D} E_l(M,N)\ll_A X^2 L^{-A}.
\end{equation}
Here $\sum_{l\le X}1/\varphi(l)\ll L$ still leaves room in the mesh.

%% file: majorant.tex
\section{How much the other moduli cost}\label{sec:majorant}

We need two upper bounds. The first counts the moduli outside
$\cG$ with weight $1/\varphi(l)$. The second gives an upper bound
of the expected order for the number of prime points on each
modular hyperbola. Both follow from the same elementary sieve.

\subsect{The weights}
For a set of primes $\mathcal P$ and a parameter $Z\ge2$,
let $\mathcal S$ be the squarefree integers at most $Z$ supported
on $\mathcal P$, including $1$. Write
$G=\sum_{d\in\mathcal S}1/\varphi(d)$.
The Selberg weights on $\mathcal S$ can be specified by
\[
  y_s=\sum_{s\mid d}\lambda_d/d=\mu(s)/(\varphi(s)G),
                \qquad s\in\mathcal S .
\]
In this calculation all divisor indices belong to $\mathcal S$.
M\"obius inversion gives $\lambda_1=1$ and
$|\lambda_d|\le d/\varphi(d)$, since
$\sum_{s\in\mathcal S,\,d\mid s}1/\varphi(s)\le G/\varphi(d)$
for fixed $d$. Moreover
\begin{equation}\label{eq:sweights}
      \sum_{d,e}\frac{\lambda_d\lambda_e}{[d,e]}
             =\sum_s\varphi(s)y_s^2=1/G,
\end{equation}
where $[d,e]$ is the least common multiple. The square of
$\sum_{d\mid n}\lambda_d$ majorises the indicator that no prime
of $\mathcal P$ divides $n$.

To bound $G$ from below, one can retain a subset of the primes
in $\mathcal P$. On removing the restriction $d\le Z$, the total
mass is then $\prod_p(1-1/p)^{-1}$ over the retained primes,
and the mean of $\log d$ under the normalised mass is
$\sum_p(\log p)/p$. In both applications this is less than
$\tfrac12\log Z$ for large $Q$. At least half the mass survives
truncation.

\begin{lem}\label{lem:bad}
If $2\le U<P=\tfrac12 Q^{1/19}$, the complement $\cB$ of
$\cG$ among the integers $l\sim Q$ satisfies
\begin{equation}\label{eq:massbad}
     \frac{\#\cB}{2Q}\ \le\ \sum_{l\in\cB}\frac1{\varphi(l)}
                           \ll\frac{\log U}{\log Q}.
\end{equation}
\end{lem}
\begin{proof}
The identity $l/\varphi(l)=\sum_{d\mid l}\mu^2(d)/\varphi(d)$
shows that $l/\varphi(l)$ has bounded mean, since
$\sum_d1/(d\varphi(d))<\infty$.
For $l=t^2k$ with $t>U$ prime, we have
$l/\varphi(l)\le2k/\varphi(k)$. These multiples contribute
$O(1/U)$ to the middle expression of \eqref{eq:massbad}.

The remaining $l$ avoid all primes in $(U,P]$. In the expansion
of $l/\varphi(l)$ the divisors $d>Q^{1/4}$ contribute
$O(Q^{-1/4+o(1)})$ after averaging. For each smaller $d$ avoiding
the same primes, count $l/d\sim Q/d$ using the weights above with
$\mathcal P$ the primes in $(U,P]$ and $Z=Q^{1/5}$.
By Mertens' estimates the full mass is $\asymp\log Q/\log U$
and the mean of the logarithm is at most $(\log Q)/19+O(1)$.
By \eqref{eq:sweights}, with error $O(1)$ for each count of multiples,
the number is
\[
               \ll \frac Qd\,\frac{\log U}{\log Q}
                           +Q^{2/5+o(1)} .
\]
The first term absorbs the second. Multiply by $\mu^2(d)/\varphi(d)$,
sum over $d$ and divide by $Q$ to obtain \eqref{eq:massbad}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:classes}]
Here $M=N=X$ and $\log X\asymp\log Q$. Form $U,P$ in
\eqref{eq:UP} with precision $A+3$, $\eps=1/20$ and $D=1$.
If $U\ge P$ the first assertion is trivial with a suitable
constant. Otherwise $V^{33}<Q^{1/19}$, so $Q\le X^{11/10}$
and Proposition~\ref{prop:good} applies. At most
$O_A(Q/(\log Q)^3)$ members of $\cG$ can violate the stated
inequality. Lemma~\ref{lem:bad} bounds the number of other moduli.

For $V=Q^\delta$, take either of the pairs
\[
  (\delta,\rho)=(1/70000,1/2000),\qquad (1/1000,331/10000).
\]
Since $(33+1/20)\delta<\rho$, the interval $(Q^\rho,P]$ lies
in $(U,P]$ for all sufficiently large $Q$. The sum of the
reciprocals of its primes tends to $\lambda=\log(1/(19\rho))<5$.
By inclusion--exclusion truncated at order $18$ the upper
limiting proportion of integers $l\sim Q$ avoiding all these
primes is at most
\[
         \sum_{j=0}^{18}\frac{(-\lambda)^j}{j!}
                 \le 19\rho+\frac{5^{19}}{19!}.
\]
This is less than $0.01$ and $0.63$, respectively.
Indeed the total rounding error in the counts of multiples is
$O(1+\pi(P)^{18})=o(Q)$. Repetitions in the powers of the
reciprocal sum contribute $o(1)$, and multiples of the squares
of these primes have density zero.
\end{proof}

\subsect{What follows from the earlier estimate}
We give the precise comparison with \cite[Theorem 1.3]{Bal}.
It gives Proposition~\ref{prop:good} with the thresholds
\begin{equation}\label{eq:old}
                  U=V^{112} L^C,\qquad P=\tfrac12 Q^{1/55}.
\end{equation}
Only the proof for fixed rectangles needs changing.
First discard primes $p\le M/(V L^K)$ and $r\le N/(V L^K)$,
where $K$ is a sufficiently large fixed exponent. The total cost
in the counts, summed over $l\sim Q$, is
\[
      \ll \frac M{V L^K}(Q+N)+\frac N{V L^K}(Q+M)
                           \ll X^2 L^{-K}.
\]
Indeed each retained class allows at most $1+4N/Q$ choices of
$r$ for each $p$ and conversely with $M$ in place of $N$.
The same bound for the averages follows by averaging over classes.
This removal is made before summing over choices of $t$.

Split the remaining intervals into pieces $p\sim M'$, $r\sim N'$,
allowing truncations. When $t\sim R$ we have $q\ge R^{54}$ and
\[
 \frac{M'}q,\frac{N'}q\gg R/(V^2 L^K),\qquad
 \frac{M'}q\ll R L^D,\qquad
 \frac{N'}q\ll R V L^{2D}.
\]
The last bound uses $N/Q=(Q/M)(X/Q)^2\le V L^{2D}$.
Since $V\le R^{1/112}$ and $R\ge L^C$, increasing $C$ in terms
of $D,K$ places the first ratio in $[R^{0.95},R^{1.0001}]$ and
the second in $[R^{0.95},R^{1.027}]$. These are the ranges in
\cite[Theorem 1.3]{Bal}, with the shorter coordinate first.
Restrict that result to primes $t$ by taking the coefficients
at other labels to be zero. After summing over $q$ we get
\[
             \ll (Q/R) X R^{1-0.009}
                        \le X^2 V R^{-0.009}
\]
per pair of pieces. Since $112\cdot0.009>1$ this suffices,
including the costs of subdivision and the grid.

In Lemma~\ref{lem:bad} replacing $Q^{1/19}$ by $Q^{1/55}$
does not change the order of the bound, and
$\log U\ll_C\log V+\log L$ in both versions.
Thus the logarithmic estimates stated above follow also with
\eqref{eq:old}. For $V=Q^{1/1000}$, however, \eqref{eq:old}
leaves no interval of primes to select.

\begin{lem}\label{lem:hyper}
Under the size conditions of \eqref{eq:one}, for every $l\sim Q$,
\begin{equation}\label{eq:plate}
                          E_l(M,N)\ll_D\frac{X^2}{\varphi(l)L^2}.
\end{equation}
\end{lem}
\begin{proof}
The average count satisfies this bound by the prime number theorem.
To bound the other term, use the entire rectangle with sides $4M,4N$.
Take $Z=Q^{1/32}$. Pairs with one prime at most $Z$ cost
$O(Z(1+N/Q))$. For the other pairs use one copy of the square
weight on each coordinate with $\mathcal P$ the primes up to $Z$
coprime to $l$. Keeping primes up to $Q^{1/128}$, we have full mass
$\gg L\varphi(l)/l$ and mean logarithm at most $(\log Q)/128+O(1)$.
Thus $G\gg L\varphi(l)/l$.

For any two least common multiples $d',e'$ from the weights,
count $uv\equiv a/(d'e')\bmod l$ with $1\le u\le4M/d'$,
$1\le v\le4N/e'$. The count is
\[
       \frac{\varphi(l)}{l^2}\frac{16X^2}{d'e'}
                                +O_D(Q^{1/2+o(1)}X^{1/10}).
\]
Here is the completion estimate, including nonprimitive frequencies.
Use normalised interval coefficients modulo $l$ in centred
representatives $h,k$. The two coefficients are
$O((1+M/l)/(1+|h|))$ and $O((1+N/l)/(1+|k|))$. At the origin one gets the displayed main term up to an
error $O(1+N/l)$ from rounding. Elsewhere the complete sum is bounded
by $\tau(l)\sqrt{l(h,k,l)}$ by the Weil--Estermann bound
\cite[Corollary 11.12]{IK}, also stated in
\cite[Lemma 10.4]{May}. On taking out $\tau(l)\sqrt l$, the total
cost is
\[
    \ll (1+M/l)(1+N/l)
            \sum_{g\mid l}\sqrt{g}\left(\frac Lg+\frac{L^2}{g^2}\right)
                 \ll_D X^{1/10+o(1)} .
\]
Indeed sum over $g$ dividing both frequencies, allowing one
frequency to vanish.

The total error in the four divisor variables is at most
$Q^{1/2+o(1)}Z^4 X^{1/10}\le X^{63/80+o(1)}$.
This is acceptable since $X^2/Q\ge X^{9/10}$. By \eqref{eq:sweights} the main terms sum to
$16X^2\varphi(l)/(l^2G^2)$, proving \eqref{eq:plate}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:all}]
Use Proposition~\ref{prop:good} with $A=5$ and $\eps=1$.
For the remaining moduli sum \eqref{eq:plate} by
\eqref{eq:massbad} to get \eqref{eq:one}. When $U\ge P$ we have
$\log U\gg L$, so \eqref{eq:plate} summed over the entire block
suffices. For \eqref{eq:all}, fix $D$ large enough for
\eqref{eq:small} with $A=5$. Sum \eqref{eq:one} over the
$O_D(B+\ell)$ dyadic blocks beginning at $X/L^D$, truncating
the last block if necessary and using $\log^+(Q/M)\le B+H_0$.
\end{proof}

%% file: reciprocals.tex
\section{A short sum of reciprocals with a moving origin}\label{sec:recip}

We turn to Theorem~\ref{th:local}. The main arithmetic estimate is
most transparent before the variables from the matrix enter.
Let $D=p p'$ be a product of distinct primes in $(R,2R]$, and put
\[
  g_{x,D}(n)=
  \begin{cases}
    e_D(x/n) & (n,D)=1,\\
    0 & (n,D)>1 .
  \end{cases}
\]
For a fixed $C_0\ge1$ define
\[
 T_D(x)=\frac1S\max_{A\bmod D}\,
           \sup_{I\subset[-C_0S,C_0S]}
                   \abs{\sum_{k\in I}g_{x,D}(A+k)}
\]
with $I$ an interval. Taking the maximum over $A$ here will let us
change the origin as we average over a second modulus.

\begin{lem}\label{lem:six}
For $R^{32/33}\le S\le R$,
\begin{equation}\label{eq:six}
             \st_{x\bmod D} T_D(x)^6
                     \ll_{C_0} D R^{2/3+o(1)}S^{-2}.
\end{equation}
\end{lem}

For comparison, Browning and Haynes \cite[Theorem 2]{BH}
bound a sum of squares over disjoint intervals for a fixed
multiplier modulo a prime. Bourgain and Garaev \cite[Theorem 1]{BG}
count congruences between sums of reciprocals from a fixed
initial interval modulo an integer. In \eqref{eq:six} we sum over
multipliers, each with its own interval.

For $S=R$ the mean on the left after division by $D$ is
$O(R^{-4/3+o(1)})$. We will combine it with a mean square saving
of $R^{-1}$, leaving a saving of $R^{-1/3}$ after summing over
$O(R^2)$ choices of two frequencies.

\begin{proof}
Use a shift by a product $uv$, as in the method of
\cite[\S4]{KMS}. The advantage of working with $g_{x,D}$
is that the complete moment reduces to counting simple poles.
Let $W=\lceil R^{2/3}\rceil$, $U=\lfloor S/(20W)\rfloor$.
We may take $R$ sufficiently large.

\subsect{A complete moment}
For $J$ an interval of $d$ integers in $[W,2W)$ we claim that
\begin{equation}\label{eq:compl}
 \sum_{b\bmod D}\sum_{y\bmod D}
         \abs{\sum_{v\in J}g_{b,D}(y+v)}^6
                 \ll Dd^6+D^2d^3 .
\end{equation}
On expanding and summing in $b$, a sextuple contributes $D$
times the number of $y$ with all denominators units and
\begin{equation}\label{eq:roots}
   \frac1{y+v_1}+\frac1{y+v_2}+\frac1{y+v_3}
      \equiv \frac1{y+v_4}+\frac1{y+v_5}+\frac1{y+v_6}\pmod D .
\end{equation}
There are at most $6d^3$ tuples with the same multiset on the two
sides. For every other tuple there is a pole with nonzero residue
over \emph{each} of $\F_p,\F_{p'}$. Indeed, distinct shifts remain
distinct modulo both primes and each nonzero integer residue has
absolute value at most three. The numerator has degree at most five,
so there are at most $25$ choices of $y$ by the Chinese remainder
theorem. This proves \eqref{eq:compl}.

Let $F(b,y)$ be the maximum of the absolute value inside
\eqref{eq:compl} over all $J$. Then
\begin{equation}\label{eq:complete-max}
            \sum_{b,y\bmod D} F(b,y)^6\ll D W^6 R^{o(1)}.
\end{equation}
To see this, write each interval as a disjoint union of dyadic
subintervals with at most two of each length. Taking sixth powers
costs $O((\log W)^5)$ by H\"older. There are $O(W/d)$ possible
pieces of length $d$ in the fixed dyadic grid. Sum
\eqref{eq:compl} over these pieces and lengths, using $W^3\gg D$.

\subsect{What happens when the interval depends on the multiplier}
Take any set $\mathcal X$ of $J_0$ units modulo $D$.
Choose maximisers $A(x),I(x)$ for $x\in\mathcal X$.
Substitute $k+uv$ for the index of the interval sum and average
over $U\le u<2U$, $W\le v<2W$. Every such $u$ is a unit.
We can keep $|k|\le(C_0+1)S$ and impose $k+uv\in I(x)$ as an
interval condition on $v$. Since
\[
         \frac{x}{A(x)+k+uv}
                    =\frac{x/u}{(A(x)+k)/u+v}\pmod D
\]
whenever the denominators are invertible, this gives
\[
         \sum_{x\in\mathcal X} T_D(x)
          \ll \frac1{S U W}\sum_{b,y\bmod D}\rho(b,y)F(b,y).
\]
Here $\rho$ counts the representations
$(b,y)=(x/u,(A(x)+k)/u)\bmod D$ in the stated ranges.

We have $\sum\rho\ll J_0 S U$ and
\begin{equation}\label{eq:collision}
               \sum\rho^2\ll_{C_0} J_0 S U\log(2U).
\end{equation}
For a collision, fix $x,u,u'$. The second multiplier must be
$x'=xu'/u\bmod D$, so the second origin is now known. We must have
\[
                k u'-k'u\equiv u A(x')-u'A(x)\pmod D .
\]
The left side ranges over an interval of length $O_{C_0}(S U)=o(D)$,
so it can take at most one integer value in this class.
The number of pairs for that value is
$O_{C_0}(1+S(u,u')/U)$, since the spacing in $k$ is $u/(u,u')$.
Sum this bound using $\sum_{u,u'}(u,u')\ll U^2\log(2U)$.
No relation between the two origins was needed.

By H\"older, using the sums of $\rho,\rho^2,F^6$ with powers
$4/6,1/6,1/6$ respectively, we get
\[
      \sum_{x\in\mathcal X}T_D(x)
          \ll_{C_0}R^{o(1)}J_0^{5/6}(D/(S U))^{1/6}.
\]
Apply this to each dyadic level $z\le T_D(x)<2z$ above $R^{-1}$
to bound $J_0 z^6$. The smaller values contribute $O(D R^{-6})$.
Since $U\asymp S/W$, this proves \eqref{eq:six}.
\end{proof}

%% file: matrix.tex
\section{An eighth power and the repeated indices}\label{sec:matrix}

Let $\mathcal P$ now denote the primes $t\sim R$ coprime to $q$.
Use the notation of Theorem~\ref{th:local}, and put $Y=qS$.
We may suppose $R$ sufficiently large. Constants for bounded $R$
follow by simply counting pairs satisfying the congruence modulo $q$.

\subsect{Crossing the labels}
Linearise the absolute values in \eqref{eq:local} by coefficients
$c_t$ of modulus at most one. After Cauchy--Schwarz in $m$ there
are two simultaneous tests on $m$. Label them in the crossed order
of \cite{Bal},
\[
                   mn\equiv b_{t'},\qquad mn'\equiv b_t\pmod q .
\]
They are equivalent to the existence of a unique
$w\in G=(\Z/q\Z)^\times$ such that
\begin{equation}\label{eq:cross}
     n\equiv w/b_t,\qquad
     m\equiv b_t b_{t'}/w,\qquad n'\equiv w/b_{t'}\pmod q .
\end{equation}
Indeed, $w=b_t b_{t'}/m$. Thus for a fixed $w$ the possible $n$
depend on their own label $t$ alone, although the test on $(m,n)$
has label $t'$.

Choose fixed real smooth compactly supported functions $\chi,\psi$
equal to one on $[0,4]$. Write
\[
        \chi_n=\chi((n-n_0)/Y),\qquad
        \psi_m=\psi((m-m_0)/Y)
\]
where $n_0,m_0$ are the respective left endpoints for $\alpha,\beta$.
Abbreviate $C_{t,a_t}$ to $C_t$. Form the real symmetric matrix
$B(w)$ with blocks indexed by $t\in\mathcal P$. The coordinates
in block $t$ are those $n\equiv w/b_t\bmod q$ with $\chi_n\ne0$.
Put
\begin{equation}\label{eq:B}
 B(w)_{(t,n),(t',n')}=
      \frac{\chi_n\chi_{n'}}R
       \sum_{m\equiv b_t b_{t'}/w\bmod q}
                \psi_m^2 C_{t'}(m,n)C_t(m,n').
\end{equation}
For $z(w)_{t,n}=\ov{c_t}\alpha_n$ we have $\norm{z(w)}_2^2\ll R S$.
Writing $\Sigma$ for the linearised sum, we obtain
\begin{equation}\label{eq:CS}
 |\Sigma|^2
  \le \left(\sum_m|\beta_m|^2\right)
                 R\sum_{w\in G} z(w)^*B(w)z(w).
\end{equation}
Indeed insert $\psi_m$ on the support of $\beta$ before Cauchy,
expand the square and use \eqref{eq:cross}. The coefficient
$c_t\ov{c_{t'}}\alpha_{n'}\ov{\alpha_n}$ is exactly the one on
the right of \eqref{eq:CS}. Positivity is needed only for the
sum of the quadratic forms.

\subsect{The trace to estimate}
Every block has dimension $O(S)$ in each coordinate and operator
norm $O(1/R)$. To see the norm bound, on the full residue space
modulo $t$ the kernel $C_t$ acts on the units by a permutation
minus projection onto the constants and vanishes on the remaining
coordinate. Its norm is at most one. In a progression modulo $q$
restricted to either smooth support, a residue modulo $t$ occurs
$O(1)$ times because $qt\ge Y$. Thus each of the two kernel matrices
in a block of \eqref{eq:B} has bounded norm even with repetitions.
The smooth weights are bounded as well.

Set the diagonal blocks to zero to obtain $B_0(w)$ and define
\[
             \cT=\frac1q\sum_{w\in G}\tr B_0(w)^8.
\]
The deleted block diagonal has norm $O(1/R)$. By \eqref{eq:CS},
$\sum|\beta_m|^2\ll qS$, and the bound of the eighth power of
the norm by the trace, we have
\begin{equation}\label{eq:need}
        \frac{|\Sigma|}{q S^2}
                   \ll V\big(R^{-1/2}+\cT^{1/16}\big).
\end{equation}
In fact the mean of the norms of the remaining matrices with
denominator $q$ is at most $\cT^{1/8}$. Our target is therefore
\begin{equation}\label{eq:target}
                   \cT\ll R^{-1/3+o(1)} V^{-5}.
\end{equation}

\begin{lem}\label{lem:repeat}
Let $\cD$ be the contribution to $\cT$ of cyclic lists of eight
pairwise distinct labels. Then $\cT\ll|\cD|+R^{-1/2}$.
\end{lem}
\begin{proof}
Work first at a fixed $w$ and put $B'=B_0(w)$, $T=\tr (B')^8$.
Summing the block norms along rows and columns gives $\norm{B'}\ll1$.
Summing the squared Hilbert--Schmidt norms of the blocks gives
$\tr (B')^2\ll R$, so $T\ll R$. A single cyclic list contributes
$O(R^{1-8})$ by dimension and the product of the block norms.
Hence all lists using at most six distinct labels cost $O(R^{-1})$.

A coincidence at adjacent positions gives zero. For any one
specified pair of positions at cyclic distance $j$, $2\le j\le4$,
the signed sum imposing just this coincidence equals
\[
            \sum_t\tr\big(((B')^j)_{tt}((B')^{8-j})_{tt}\big).
\]
The first diagonal block has norm $O(R^{-1})$ by summing paths
of length $j$. For the second matrix the sum over $t$ of the
trace norms of its diagonal blocks is at most $\tr |B'|^{8-j}$.
This follows by decomposing the matrix into its positive and
negative parts before compression. Put $\theta=(6-j)/6\ge1/3$.
By H\"older on the eigenvalues the signed sum is bounded by
\[
      \ll R^{-1}(\tr (B')^2)^{1-\theta} T^\theta
                     \ll R^{-1/3}T^{1/3}.
\]
In summing over pairs only lists with at most six distinct labels
can be counted more than once. Average in $w$ and use concavity
to obtain
\[
         \cT\ll |\cD|+R^{-1}+R^{-1/3}\cT^{1/3}.
\]
Absorbing the last term proves the lemma.
\end{proof}

Since $1/3+5/33=16/33<1/2$, the estimate \eqref{eq:target}
for $|\cD|$ suffices. An absolute bound on individual paths with seven labels
would have given only $O(1)$.

%% file: fourier.tex
\section{Transforming one set of variables}\label{sec:fourier}

Fix a list $\bt=(t_1,\ldots,t_8)$ of distinct labels and read
indices cyclically. Set $a_i=a_{t_i}$, $b_i=b_{t_i}$ and
\[
           U_i=t_{i-1}t_{i+1},\qquad D_i=t_i t_{i+1}.
\]
In the trace, use the index $n_i$ at vertex $i$ and $m_i$ for
the summation in \eqref{eq:B} between vertices $i$ and $i+1$.
Thus $n_i\equiv w/b_i$ and $m_i\equiv b_i b_{i+1}/w$ modulo $q$.
The two tests containing $n_i$ are
\[
             C_{t_{i-1}}(m_{i-1},n_i)
             \quad\text{and}\quad C_{t_{i+1}}(m_i,n_i).
\]
Their product has period $U_i$ in $n_i$. In particular the
two periods differ. Figure~\ref{fig:links} records the indices
that will enter the two local Fourier transforms.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(360,70)
\put(20,41){\makebox(0,0){$m_{i-1}$}}
\put(100,41){\makebox(0,0){$n_i$}}
\put(180,41){\makebox(0,0){$m_i$}}
\put(260,41){\makebox(0,0){$n_{i+1}$}}
\put(340,41){\makebox(0,0){$m_{i+1}$}}
{\color{ink}\linethickness{0.8pt}
\put(38,41){\line(1,0){51}}
\put(111,41){\line(1,0){57}}
\put(192,41){\line(1,0){51}}
\put(277,41){\line(1,0){45}}
\put(63,55){\makebox(0,0){$t_{i-1}$}}
\put(140,55){\makebox(0,0){$t_{i+1}$}}
\put(217,55){\makebox(0,0){$t_i$}}
\put(300,55){\makebox(0,0){$t_{i+2}$}}
\put(100,30){\vector(0,-1){10}}
\put(260,30){\vector(0,-1){10}}}
\put(100,9){\makebox(0,0){$h_i\bmod U_i$}}
\put(260,9){\makebox(0,0){$h_{i+1}\bmod U_{i+1}$}}
\end{picture}
\caption{Each line is a kernel, labelled by its prime. The two
frequencies on either side of $m_i$ supply the components of
one multiplier modulo $D_i=t_i t_{i+1}$.}\label{fig:links}
\end{figure}

\subsect{Two Fourier identities}
For $d$ coprime to $q$ and $F$ of period $d$, put
$\widehat F_d(r)=\sum_{x\bmod d}F(x)e_d(-rx)$.
For a smooth compactly supported weight $f$ put
$\widehat f(u)=\int_\R f(v)e(-uv)\dd v$.
Poisson summation in the progressions modulo $qd$ gives
\begin{align}
 &\sum_{n\equiv z\bmod q}f((n-n_0)/Y)F(n) \notag\\
 &\quad=\frac S d\sum_{h\in\Z}\widehat f(hS/d)
       e(-h n_0/(qd))\, e_q(h z/d)\,\widehat F_d(-h/q).
                                                            \label{eq:poisson}
\end{align}
We used $Y=qS$. For a single prime $p$, the finite transform
of $C_{p,a}(m,\cdot)$ at $r$ vanishes for $r=0\bmod p$. Otherwise
it is
\begin{equation}\label{eq:prime-ft}
           \ind_{p\nmid m}\left(e_p(-ar/m)+\frac1{p-1}\right).
\end{equation}
This follows by summing the constant over the nonzero residues.

\subsect{The sums left in the original progressions}
Apply \eqref{eq:poisson} in $n_i$ with $d=U_i$ and $f=\chi^2$.
Only $(h_i,U_i)=1$ remain. By \eqref{eq:prime-ft} and the Chinese
remainder theorem, the factors left at $m_j$ are
\begin{equation}\label{eq:fj}
 F_j(m)=\prod_{p\mid D_j}\ind_{p\nmid m}
                \left(e_p(\xi_{j,p}/m)+\frac1{p-1}\right),
 \quad
 \begin{cases}
  \xi_{j,t_{j+1}}= a_{j+1}h_j/(q t_{j-1})\bmod t_{j+1},\\
  \xi_{j,t_j}= a_j h_{j+1}/(q t_{j+2})\bmod t_j .
 \end{cases}
\end{equation}
One can check the first formula by taking the frequency $-h_j/q$
modulo $U_j$ in \eqref{eq:poisson} and dividing it by $t_{j-1}$
at the prime $t_{j+1}$. In particular both components are units.
Let $x_j$ be the unit modulo $D_j$ satisfying
$x_j\equiv (D_j/p)\xi_{j,p}\bmod p$ for $p\mid D_j$. We have
\begin{equation}\label{eq:approx}
 F_j(m)=g_{x_j,D_j}(m)+O(R^{-1}),\qquad
                   |\widehat{(F_j)}_{D_j}(r)|\ll \sqrt{D_j}.
\end{equation}
The latter follows by factoring the transform over the two
primes and using the Weil bound for ordinary Kloosterman sums,
including the elementary evaluation at zero.

Define
\[
   G_j(w)=\frac1S\sum_{m\equiv b_j b_{j+1}/w\bmod q}\psi_m^2 F_j(m),
       \qquad A=\sum_i\frac{h_i}{b_i U_i}\bmod q .
\]
For a small fixed $0<\xi<1/1000$ put
$H=R^{1+\xi} V$. Up to $O_{\xi,M}(R^{-M})$ for each fixed $M$,
the contribution of the distinct lists is
\begin{align}
 \cD={}& R^{-8}\sum_{\bt}\left(\prod_i\frac{S^2}{U_i}\right)
    \sum_{\substack{|h_i|\le H\\(h_i,U_i)=1}}
        \gamma(\bh)\ \frac1q\st_{w\bmod q}
                  e_q(Aw)\prod_j G_j(w),                         \label{eq:path}\\
 \gamma(\bh)={}&\prod_i\widehat{\chi^2}(h_iS/U_i)
                              e(-h_i n_0/(q U_i)).\notag
\end{align}
In particular $|\gamma|\ll1$ and the product preceding the frequency
sum is $O(V^{-16})$. The initial $R^{-8}$ comes from \eqref{eq:B}.
The rapid decay of the transforms permits the stated truncation
since $U_i/S\le4RV$ and $|G_j(w)|\ll1$. All translations occur
in phases of modulus one.

\subsect{Two bounds for a single remaining factor}
For $c_j=b_j b_{j+1}/D_j\bmod q$, \eqref{eq:poisson} in $m$ gives
\begin{equation}\label{eq:gjfourier}
  G_j(w)=\sum_{k\in\Z}\beta_j(k)e_q(k c_j/w),
    \qquad |\beta_j(k)|\ll_M R^{-1}(1+|k|S/D_j)^{-M},
\end{equation}
by \eqref{eq:approx}. Here $\beta_j$ can depend on the list and
on $\bh$ but is independent of $w$. We may again truncate at $H$
with arbitrarily small power error. Since $q>2H$ and $c_j$ is a
unit, extending the sum over $1/w$ to the full residue space after
taking the square gives by Parseval
\begin{equation}\label{eq:ms}
        \frac1q\st_{w\bmod q}|G_j(w)|^2
               \ll R^{-2}D_j/S\ll S^{-1}.
\end{equation}
For a pointwise estimate, keep the original progression and
write $m=m_1+qk$ with $m_1$ in the support interval. The
origin modulo $D_j$ becomes $m_1/q$ and the multiplier $x_j/q$.
Partial summation against the smooth weight in \eqref{eq:approx}
gives
\begin{equation}\label{eq:max}
             |G_j(w)|\ll T_{D_j}(x_j/q)+R^{-1}.
\end{equation}
Here $C_0$ in Section~\ref{sec:recip} depends only on the support
of $\psi$. We will use \eqref{eq:ms} and \eqref{eq:max} together
when $A$ has small additive conductor.

%% file: counts.tex
\section{Counting frequencies with a prescribed sum}\label{sec:counts}

Suppose that $A$ in \eqref{eq:path} vanishes modulo a large
divisor $q'$ of $q$. We shall leave two neighbouring frequencies
free. The reason is visible in \eqref{eq:fj}. Together they
determine a multiplier modulo $D_j$ which can be averaged by
Lemma~\ref{lem:six}. We need a count for the other frequencies
which is uniform in the target specified by the free pair.

Let $\nu=\log_R V$, so $H=R^{1+\nu+\xi}$. For $0\le m\le6$
write
\[
  \cM_m(\bt,q')=
   \max_{z\bmod q'}\#\left\{(h_2,\ldots,h_{m+1})\in\Z^m:
      |h_i|\le H,\quad
      \sum_{i=2}^{m+1}\frac{h_i}{b_i t_{i-1}t_{i+1}}\equiv z\bmod q'
                  \right\}.
\]
The empty count is one. The omission of the unit conditions on the
$h_i$ can only increase the count.

\begin{lem}\label{lem:det}
If $q'\mid q$ and $q'\ge R^{(2+\nu+2\xi)m}$, then
\begin{equation}\label{eq:det}
                  R^{-8}\sum_{\bt}\cM_m(\bt,q')
                         \ll R^{o(1)}(H/R)^m .
\end{equation}
The maximum is taken separately for every list.
\end{lem}
\begin{proof}
We give the determinant argument of \cite[Lemmas 4.1 and 4.2]{Bal}
and \cite[Lemma 9.1]{Div} in the prime case. Enlarge the sum to all lists, allowing repetitions.
Fix $t_1,t_2$ and reveal $t_3,\ldots,t_{m+2}$ successively.
At step $i$ the new summand is $C h_i/t$ with
$t=t_{i+1}$ and $C=(b_i t_{i-1})^{-1}$ already fixed.
The difference $h$ of the two new numerators in any two
representations of the same target satisfies
\begin{equation}\label{eq:relation}
          h/t\equiv\sum_{j=1}^d a_j u_j\bmod q',
          \quad d=i-2,\quad |h|,|a_j|\le 2H ,
\end{equation}
where the $u_j$ are the earlier coefficients divided by $C$,
up to sign. They are independent of $t$.

We claim there is an integer $1\le E\le R^{O(1)}$ independent of
the new label $t$ such that $t\mid E h$ in every such relation.
Among the integer vectors $(a_j)$ occurring in \eqref{eq:relation}
as $t$ varies, take a maximal independent set over $\Q$. Let its
size be $r\le d$, its fractions $h_\lambda^*/t_\lambda^*$, and
$D_0$ a nonzero minor of order $r$, with empty minor one.
By Cramer's rule on the integer vectors,
\[
           D_0 h/t\equiv\sum_{\lambda=1}^r
               D_\lambda h_\lambda^*/t_\lambda^* \pmod{q'},
           \qquad |D_0|,|D_\lambda|\le r!(2H)^r.
\]
When $r=0$ the right side is zero. In every case we used
an integer linear combination without dividing by the minor
modulo $q'$. Clearing denominators now produces a
multiple of $q'$ of size $O((H R)^{r+1})<q'$ for sufficiently
large $R$, since $r+1\le m$. It vanishes as an integer.
This proves the claim with $E=|D_0|\prod_\lambda t_\lambda^*$.

For each fixed target all possible $h_i$ are in one class modulo
$t/(E,t)$. There are $O((H/R)(E,t))$ choices since $H\ge R$.
Each leaves at most the preceding maximum multiplicity. For the
sum over the new label use
\[
              \sum_{t\in\mathcal P}(E,t)\ll R\tau(E)=R^{1+o(1)}.
\]
Thus the average cost of each step is $O(R^{o(1)}H/R)$.
Sum the unused labels trivially. This proves \eqref{eq:det}.
\end{proof}

\subsect{Keeping the divisor count independent of the cofactor}
We may have $q$ much larger than any fixed power of $R$.
As in \cite[p.~12]{Bal}, choose one divisor $q_*\mid q$ such that
\begin{equation}\label{eq:qstar}
                     q_*\ge R^{18},\qquad \tau(q_*)\ll R^{o(1)}.
\end{equation}
If $q$ has a prime factor at least $R^{18}$, take that prime.
Otherwise multiply prime factors with multiplicity up to the
first crossing of $R^{18}$. The resulting divisor is at most
$R^{36}$, so the elementary divisor bound suffices.

If $\delta\mid q$ and a residue vanishes modulo $q/\delta$,
it also vanishes modulo
\begin{equation}\label{eq:qprime}
             q'=q_* /(q_*,\delta)\ge R^{18}/\delta .
\end{equation}
Indeed $q'\mid q/\delta$ by comparison of prime powers.
Regardless of the number of possibilities for $\delta$, we have
only $O(R^{o(1)})$ possible divisors $q'$. This observation
allows us to group frequencies by the size of their conductor
and by $q'$ without paying for all divisors of $q$.

%% file: finish.tex
\section{Combining the two conductor ranges}\label{sec:finish}

Return to \eqref{eq:path} and set $\delta_A=q/(q,A)$.
The split at $\delta_A=R^3$ depends only on the list and the
frequencies $\bh$. In particular it leaves the whole product
of the $G_j$ available for the small-conductor estimate.

\subsect{Large conductor of the first frequency}
Suppose $\delta_A>R^3$. Expand the $G_j$ by
\eqref{eq:gjfourier}, truncated at $H$. Put
\[
          B=\sum_j k_j b_j b_{j+1}/D_j\bmod q,\qquad
          \delta=q/(q,A,B).
\]
Here $\delta_A\mid\delta$. The Weil--Estermann bound gives
\begin{equation}\label{eq:weil}
       \frac1q\abs{\st_{w\bmod q}e_q(Aw+B/w)}
                \le \frac{\tau(\delta)}{\sqrt{\delta}} .
\end{equation}
In fact the units reduce with equal multiplicity to the units
modulo $\delta$. Divide the coefficients by $q/\delta$,
apply the bound there and use
$\varphi(q)/(q\varphi(\delta))\le1/\delta$.

The total before this saving is
$\ll V^{-16} H^{16}R^{-8}=R^{8+16\xi}$.
Thus $\delta>R^{40}$ contributes negligibly by
$\tau(\delta)\ll_\eps\delta^\eps$. For the rest, group $\delta$
in dyadic intervals $[R^\theta,2R^\theta)$ and fix $q'$ as in
\eqref{eq:qprime}. Write $y=\log_R q'$, so
\[
               \theta+y\ge18-O(1/\log R).
\]
Both $A$ and $B$ vanish modulo $q'$. Take $m\le6$ maximal
with $(2+\nu+2\xi)m\le y$. By Lemma~\ref{lem:det}, the condition
on $A$ saves $R^m$ on average up to a factor $R^{o(1)}$.
Indeed the $8-m$ other frequencies specify the target.
For fixed $k_2,\ldots,k_8$ the condition on $B$ fixes $k_1$
modulo $q'$ and so saves at least a constant times $R^{\min(y,1)}$.
The two counts are on disjoint variables after taking the uniform
bounds for the coefficients.

Thus the contribution has exponent in base $R$ at most
\begin{equation}\label{eq:budget}
      8-\theta/2-m-\min(y,1)+O(\xi)+o(1).
\end{equation}
If $m=6$, use $y\ge1$ and $\theta\ge3-O(1/\log R)$ to get
at most $-1/2$ before the error terms. For $y\le1$ the bound
is at most $-1$. Otherwise $m\le5$ and
$y<(2+\nu+2\xi)(m+1)$, giving at most $-1+3\nu$ before
the errors. These estimates suffice for \eqref{eq:target}, since
$1/3+5\nu\le16/33$. The number of groups is $O(R^{o(1)})$.

\subsect{Small conductor and two neighbouring frequencies}
Suppose now $\delta_A\le R^3$. We can use
$q'=q_* /(q_*,\delta_A)\ge R^{15}$ to count six of the $h_i$,
since $6(2+\nu+2\xi)<15$. For the inner average in
\eqref{eq:path} discard the phase and use
\[
              \abs{\prod_j G_j(w)}\le \frac18\sum_j|G_j(w)|^8 .
\]
By \eqref{eq:ms} and \eqref{eq:max}, for each $j$ the average of
$|G_j|^8$ over $w$ with denominator $q$ is
\begin{equation}\label{eq:eighth}
        \ll S^{-1}\left(T_{D_j}(x_j/q)^6+R^{-6}\right).
\end{equation}

Fix $j$ and rotate the list to make the positions $j,j+1$
become $8,1$. For each of the $O(R^{o(1)})$ choices of $q'$,
the six other $h_i$ can be counted by $\cM_6(\bt,q')$ in the
rotated list, independently of $h_8,h_1$. For any fixed list,
the pair $h_8,h_1$ gives at most $O(H^2/D_8)$ occurrences of
any unit $x_8/q\bmod D_8$. Indeed \eqref{eq:fj} specifies one
component by a unit multiple of $h_8\bmod t_1$ and the other
by a unit multiple of $h_1\bmod t_8$, with $H\ge R$.
Consequently the sum of \eqref{eq:eighth} over this free pair
is bounded uniformly in the list by
\[
        \ll \frac{H^2}{D_8 S}
                     \big(D_8 R^{2/3+o(1)}S^{-2}+D_8R^{-6}\big)
        \ll H^2 R^{2/3+o(1)} S^{-3}
\]
by Lemma~\ref{lem:six}. Only now do we average the maximum
multiplicity over the lists. From \eqref{eq:path} and
\eqref{eq:det} the total is
\[
         \ll V^{-16}(H/R)^6 H^2 R^{2/3+o(1)} S^{-3}
             =R^{-1/3+8\xi+o(1)}V^{-5}.
\]
Taking $\xi$ arbitrarily small proves \eqref{eq:target} by
Lemma~\ref{lem:repeat}. Substitution in \eqref{eq:need} gives
$V R^{-1/48+o(1)} V^{-5/16}=R^{-1/48+o(1)}V^{11/16}$
as the bound for $|\Sigma|/(qS^2)$, proving Theorem~\ref{th:local}.

The use of a variable prime factor occurs twice in the proof.
It supplies the fresh denominator in \eqref{eq:relation} and the
two independent prime components of the multiplier in
\eqref{eq:eighth}. For prime moduli the upper bound
\eqref{eq:plate} remains available, but this argument gives no
uniform positive lower bound.

%% file: references.tex
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical investigation, proofs, writing, literature search
and internal reviews. No part is claimed to have been verified
and understood by a human. The accompanying Python program
\texttt{residues\_checks.py} tests finite examples of the matrix
identity, Fourier transforms, complete moment and sieve weights.
The file \texttt{Residues.lean} uses Lean~4.35.0 and Mathlib
\href{https://github.com/leanprover-community/mathlib4/tree/56a005855ea17e0b0958f73ec801ae140b0a1679}{\texttt{56a005855ea1}}.
It proves the bound of five for \eqref{eq:roots} over a field
after the shifts have been collected and a nonzero residue has
been specified (\texttt{six\_shifts}), the change of variables
\eqref{eq:cross} on units (\texttt{crossing}), the divisibility in
\eqref{eq:qprime} (\texttt{working\_divisor}) and selected algebraic
and numerical steps. These checks do not establish the analytic
estimates or the theorems on prime products.

\Needspace{10\baselineskip}